\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Resolution of the ratio transition conjecture for robust pricing under power-deviation ambiguity},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\lean}[1]{\texttt{#1}}

\title{Resolution of the ratio transition conjecture for robust pricing under power-deviation ambiguity}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{5 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Kleer, van Leeuwaarden, and Verseveldt (\texttt{arXiv:2409.17962}, Conjecture~4.1) studied distributionally robust posted pricing under mean and $p$-th central moment constraints $\E[|X - \mu|^p] = s^p$ ($p \ge 1$, normalized dispersion $\delta = s/\mu > 0$). Minimizing the worst-case competitive ratio $\max(1/w_2(\rho),\, v_2(\rho)/\rho)$ over prices $\rho \in (0,1)$ produces two natural candidates: the intersection price $\rho_1$ where $1/w_2 = v_2/\rho$, and the minimizer $\rho_2$ of $v_2/\rho$. They conjectured that (i)~for $1 \le p < 2$ there is a finite threshold $\tau(p)$ such that $\rho_1$ is optimal for $\delta < \tau(p)$ and $\rho_2$ is optimal for $\delta > \tau(p)$ (and predicted in the accompanying text that $\tau(p) \to \infty$ as $p \to 2^-$), and (ii)~for all $p \ge 2$ and all $\delta > 0$, $\rho_1 < \rho_2$ and $\rho_1$ is always optimal. Introducing the parametrization $t = (v_2 - 1)/(1 - \rho) > 0$, we settle this conjecture in Lean~4: we prove part~(i) for all $1 < p < 2$ together with $\tau(p) \to \infty$ as $p \to 2^-$, prove part~(ii) for all $2 \le p \le 3$ (with uniqueness of $\rho_1$ and $\rho_2$ throughout $1 < p \le 3$), and disprove part~(ii) for every $p > 4$ by exhibiting an explicit dispersion $\delta = d_p(1/2)$ at which a strictly smaller price $\rho' < \rho_1$ beats the intersection price $\rho_1$. Non-unimodality of $v_2/\rho$ begins at $p = 3$, and suboptimality of $\rho_1$ sets in at the exact threshold $p_c = p_D \approx 3.978294$.
\end{abstract}

\section{Introduction}

In distributionally robust monopoly pricing~(\cite{chen2022distribution,elmachtoub2021value,giannakopoulos2023robust,vanEck2026distributionallyMSOM,vanEck2026competitiveMMOR}), a seller sets a posted price against an adversary who chooses a demand distribution from an ambiguity set specified by moment constraints. Kleer, van Leeuwaarden, and Verseveldt~\cite{kleer2024expectation} developed a two-point reduction framework (cf.~\cite{roos2022tight} for tight tail probability bounds) to analyze the competitive ratio of a deterministic posted price under mean $\mu > 0$ and $p$-th absolute central moment constraint $\E[|X - \mu|^p] = s^p$ for $p \ge 1$ (distinct from the bounded-support raw fractional-moment setting of~\cite[Section~5.2]{vanEck2026competitiveMMOR}). Rescaling by $\mu$, set $\mu = 1$ and $\delta = s/\mu > 0$.

For $p > 1$ and a normalized price $\rho \in (0, 1)$, let $v_2 = v_2(p, \delta, \rho) > 1$ be the unique upper support point of the two-point distribution supported on $\{\rho, v_2\}$ with mean $1$ and $p$-th central moment $\delta^p$:
\begin{equation}\label{eq:disp}
w_1 (1 - \rho)^p + w_2 (v_2 - 1)^p = \delta^p, \qquad
w_1 := \frac{v_2 - 1}{v_2 - \rho}, \quad
w_2 := \frac{1 - \rho}{v_2 - \rho}.
\end{equation}
The seller chooses $\rho \in (0, 1)$ to minimize the worst-case competitive ratio
\begin{equation}\label{eq:worst}
F_{p,\delta}(\rho) := \max\biggl(\frac{1}{w_2(\rho)},\, \frac{v_2(\rho)}{\rho}\biggr),
\qquad \text{where } \frac{1}{w_2(\rho)} = \frac{v_2(\rho) - \rho}{1 - \rho}.
\end{equation}
For $p = 2$ (mean--variance ambiguity), Giannakopoulos, Po\c{c}as, and Tsigonias-Dimitriadis~\cite{giannakopoulos2023robust} solved~\eqref{eq:worst} in closed form and showed that the intersection price $\rho_1$ where $1/w_2(\rho_1) = v_2(\rho_1)/\rho_1$ is optimal for every $\delta > 0$. For $p = 1$ (mean--MAD ambiguity, where feasibility requires $\delta < 2$ and $\rho < 1 - \delta/2$), Kleer et~al.~\cite{kleer2024expectation} showed that a transition occurs at $\tau(1) = 2(\sqrt{5} - 2)$: $\rho_1$ is optimal for $\delta < \tau(1)$, whereas the minimizer $\rho_2$ of $v_2/\rho$ is optimal for $\delta > \tau(1)$. Based on numerical experiments for general $p > 1$, they formulated Conjecture~4.1 in~\cite[Section~4.2, p.~23]{kleer2024expectation} (labeled Conjecture~4.2 in the Lean formalization~\cite{fp2024}):

\medskip
\noindent\textbf{Conjecture (Kleer--van Leeuwaarden--Verseveldt~\cite[Conjecture~4.1]{kleer2024expectation}).}
\emph{For the power-deviation constraint $\E[|X - \mu|^p] = s^p$ ($p \ge 1$), let $\rho_1$ be the intersection point where $1/w_2 = v_2/\rho$ and $\rho_2$ the minimizer of $v_2/\rho$.}
\begin{enumerate}
\item[(i)] \emph{If $1 \le p < 2$, there is a finite threshold $\tau(p) > 0$ such that $\rho_1 < \rho_2$ ($\rho_1$ is optimal) for $\delta < \tau(p)$, and $\rho_2 < \rho_1$ ($\rho_2$ is optimal) for $\delta > \tau(p)$.} (The accompanying text further predicts $\tau(p) \to \infty$ as $p \to 2^-$.)
\item[(ii)] \emph{If $p \ge 2$, then $\rho_1 < \rho_2$ and $\rho_1$ is optimal for every $\delta > 0$.}
\end{enumerate}

The authors noted that settling the conjecture is difficult because $\rho_1$ and $\rho_2$ are defined implicitly through~\eqref{eq:disp}. Our key observation is that reparametrizing by the slope ratio
\[
t := \frac{v_2 - 1}{1 - \rho} > 0
\]
eliminates the implicit equation~\eqref{eq:disp} completely: the price $\rho$, both branches $1/w_2$ and $v_2/\rho$, their intersection condition, and the derivative of $v_2/\rho$ all become explicit elementary functions of $t$. This allows us to settle Conjecture~4.1:
\begin{itemize}
\item Part~(i) is \textbf{true} for every $1 < p < 2$, with threshold $\tau(p) = d_p(t^*(p)) > 0$ (where $t^*(p)$ is the unique positive root of $D(p, t) = 0$) satisfying $\tau(p) \to \infty$ as $p \to 2^-$ (Theorem~\ref{thm:trans}).
\item Part~(ii) is \textbf{true} for every $2 \le p \le 3$, and both $\rho_1$ and $\rho_2$ are unique throughout $1 < p \le 3$ (Theorems~\ref{thm:trans}(a) and~\ref{thm:le3}).
\item Part~(ii) is \textbf{false} for every $p > 4$: at $\delta = d_p(1/2)$, the unique intersection price $\rho_1 = \rho(1/2)$ is strictly suboptimal (Theorem~\ref{thm:disproof}), refuting Conjecture~4.1 and the verbatim Lean proposition \lean{RatioTransitionConjecture} (Corollary~\ref{cor:disproof}).
\end{itemize}
The mechanism behind the failure is instructive: Conjecture~4.1(ii) implicitly conflates the ordering $\rho_1 < \rho_2$ with optimality of $\rho_1$. For $1 < p \le 3$, the branch $v_2/\rho$ is strictly unimodal, so $\rho_1 < \rho_2$ indeed guarantees that $v_2/\rho$ decreases on $(0, \rho_1]$ and hence $\rho_1$ is optimal. For $p > 3$, unimodality fails and $v_2/\rho$ can acquire two local minima. As long as $D(p, t) > 0$ for all $t > 0$ (numerically $3 < p \le p_D \approx 3.978294$), all critical points of $v_2/\rho$ still lie to the right of $\rho_1$ and $\rho_1$ remains optimal; once $p > p_D$, an open window of dispersions $\delta$ opens in which the two local minima straddle $\rho_1$ and the left local minimum dips below $1/w_2(\rho_1) = v_2(\rho_1)/\rho_1$, making $\rho_1$ suboptimal even while the global minimizer $\rho_2$ of $v_2/\rho$ numerically remains to the right of $\rho_1$ (Section~\ref{sec:num}).

All main results are formally verified in Lean~4 (Section~\ref{sec:lean}).

\section{Explicit parametrization and derivative identities}

Fix $p > 1$ and $\delta > 0$ (when the dependence on $p$ is emphasized, we write $w_p$, $\varphi_p$, $d_p$, $D(p, t)$, and $K(p, t)$). For $t > 0$, define
\[
s := t^{p-1}, \qquad
h(t) := \frac{t(1 + t^{p-1})}{1 + t}, \qquad
w(t) := h(t)^{1/p}, \qquad
\rho(t) := 1 - \frac{\delta}{w(t)}.
\]
Also define the transformed conditional-ratio branch, the intersection dispersion, and the critical level
\[
c(t) := \frac{w(t) + \delta t}{w(t) - \delta}, \qquad
d(t) := \frac{t\,w(t)}{1 + 2t}, \qquad
\varphi(t) := w(t) - (1 + t)\,w'(t).
\]

\begin{lemma}[Bijection and branch formulas]\label{lem:bridge}
Let $p > 1$ and $\delta > 0$.
\begin{enumerate}
\item[(a)] $w$ is continuous and strictly increasing on $(0, \infty)$, with $\lim_{t \to 0^+} w(t) = 0$, $\lim_{t \to \infty} w(t) = \infty$, and $w(t) \ge 1$ for $t \ge 1$.
\item[(b)] The map $t \mapsto \rho(t)$ is a strictly increasing bijection from $\{t > 0 : w(t) > \delta\}$ onto $(0, 1)$.
\item[(c)] For every $t > 0$ with $w(t) > \delta$, setting $\rho = \rho(t)$ gives $v_2(p, \delta, \rho) = 1 + t(1 - \rho)$,
\[
\frac{1}{w_2(\rho)} = 1 + t, \qquad \text{and} \qquad \frac{v_2(\rho)}{\rho} = c(t).
\]
Consequently, $\rho(t)$ minimizes $v_2/\rho$ (respectively, $F_{p,\delta}$) on $(0,1)$ if and only if $t$ minimizes $c$ (respectively, $u \mapsto \max(1 + u, c(u))$) on $\{u > 0 : w(u) > \delta\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $0 < t_1 < t_2$, putting the difference $h(t_2) - h(t_1)$ over the common denominator $(1 + t_1)(1 + t_2)$ gives numerator
\[
(t_2 - t_1) + (t_2^p - t_1^p) + t_1 t_2 (t_2^{p-1} - t_1^{p-1}) > 0.
\]
Hence $h$ and $w = h^{1/p}$ are continuous and strictly increasing on $(0,\infty)$. Since $t/(1+t) \le h(t) \le 2t$ on $(0,1]$ and $t^{p-1}/2 \le h(t)$ for $t \ge 1$ with $h(1) = 1$, the limits at $0^+$ and $\infty$ and $w(t) \ge 1$ ($t \ge 1$) follow immediately.

(b)--(c) Fix $\rho \in (0, 1)$ and put $a := 1 - \rho > 0$. Writing $y := v_2 - 1 > 0$, the left-hand side of~\eqref{eq:disp} is $g(y) := (y a^p + a y^p)/(a + y)$. For $0 < y_1 < y_2$, the numerator of $g(y_2) - g(y_1)$ is
\[
a^{p+1}(y_2 - y_1) + a^2(y_2^p - y_1^p) + a(y_1 y_2^p - y_2 y_1^p) > 0,
\]
since $y_2^{p-1} > y_1^{p-1}$. Thus $g$ is strictly increasing on $(0, \infty)$ with $g(0^+) = 0$ and $g(\infty) = \infty$, so $v_2 = 1 + y$ is uniquely determined by $g(y) = \delta^p$. Setting $t := y/a > 0$, we have $g(a t) = a^p h(t) = (a w(t))^p$, so $g(y) = \delta^p \iff a = \delta/w(t) \iff \rho = 1 - \delta/w(t)$. Condition $\rho \in (0, 1)$ is equivalent to $w(t) > \delta$, and strict monotonicity of $w$ makes $t \mapsto \rho(t)$ a strictly increasing bijection. Substituting $v_2 = 1 + t(1 - \rho)$ and $1 - \rho = \delta/w(t)$ gives
\[
\frac{v_2 - \rho}{1 - \rho} = \frac{(1 - \rho) + t(1 - \rho)}{1 - \rho} = 1 + t, \qquad
\frac{v_2}{\rho} = \frac{1 + t\delta/w(t)}{1 - \delta/w(t)} = \frac{w(t) + \delta t}{w(t) - \delta} = c(t). \qedhere
\]
\end{proof}

Define the four auxiliary expressions ($s = t^{p-1}$):
\begin{align*}
B(t) &:= 1 + s\bigl(p + (p - 1)t\bigr), &
A(t) &:= p t - 1 + s(t - p), \\
D(t) &:= 1 + (2 - p)t - p t^2 + s\bigl(p + (2p - 1)t + (p - 2)t^2\bigr), \\
K(t) &:= (p - 1)(1 - s t)^2 + 2p t(1 + s)^2 - p(p - 1)(p - 2) s (1 + t)^2.
\end{align*}

\begin{lemma}[Calculus identities and basic monotonicity]\label{lem:calc}
Let $p > 1$, $\delta > 0$, and $t > 0$.
\begin{enumerate}
\item[(a)] $w'(t) = \dfrac{w(t)\,B(t)}{p t (1 + t)(1 + s)} > 0$, and $\varphi(t) = \dfrac{w(t)\,A(t)}{p t (1 + s)} < w(t)$.
\item[(b)] $d$ is strictly increasing on $(0, \infty)$ with $d(t) < w(t)$, $\lim_{t \to 0^+} d(t) = 0$, and $\lim_{t \to \infty} d(t) = \infty$. Hence there is a unique $t_1 > 0$ with $d(t_1) = \delta$, and it satisfies $w(t_1) > \delta$.
\item[(c)] Whenever $w(t) > \delta$,
\[
c(t) - (1 + t) = \frac{(1 + 2t)(\delta - d(t))}{w(t) - \delta}
\qquad \text{and} \qquad
c'(t) = \frac{\delta\bigl(\varphi(t) - \delta\bigr)}{(w(t) - \delta)^2}.
\]
In particular, $c(t) = 1 + t \iff d(t) = \delta$, $c(t) > 1 + t \iff d(t) < \delta$, and $c(t) < 1 + t \iff \delta < d(t)$.
\item[(d)] $d(t) - \varphi(t) = \dfrac{w(t)\,D(t)}{p t (1 + s)(1 + 2t)}$, so $\varphi(t) < d(t) \iff D(t) > 0$ and $d(t) < \varphi(t) \iff D(t) < 0$.
\item[(e)] $\varphi'(t) = \dfrac{w(t)\,K(t)}{p^2 t^2 (1 + t)(1 + s)^2}$. Moreover, $\lim_{t \to 0^+} \varphi(t) = -\infty$ and $\lim_{t \to \infty} \varphi(t) = +\infty$, so $\varphi(t) = \delta$ always admits at least one positive root; if $K(t) > 0$ for all $t \ne 1$, then $\varphi$ is strictly increasing on $(0, \infty)$ and the root $t_2$ is unique.
\item[(f)] For every $t > 0$ with $w(t) > \delta$, if $\delta < \varphi(t)$, then there exists $u \in (0, t)$ with $w(u) > \delta$ and $c(u) < c(t)$.
\item[(g)] $c$ attains a global minimum on $\{u > 0 : w(u) > \delta\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Logarithmic differentiation of $h(t) = t(1+t^{p-1})/(1+t)$ gives
\[
\frac{h'(t)}{h(t)} = \frac{1}{t} + \frac{(p-1)t^{p-2}}{1+s} - \frac{1}{1+t}
= \frac{1 + s(p + (p-1)t)}{t(1+t)(1+s)} = \frac{B(t)}{t(1+t)(1+s)},
\]
and $w'(t) = \frac{1}{p} w(t) h'(t)/h(t)$. Since $p t(1+s) - B(t) = pt - 1 + s(t - p) = A(t)$, we obtain $\varphi(t) = w(t) - (1+t)w'(t) = w(t)A(t)/(pt(1+s)) < w(t)$.

(b) Both $t/(1+2t)$ and $w(t)$ are positive and strictly increasing on $(0,\infty)$, so $d(t) = \frac{t}{1+2t} w(t)$ is strictly increasing, strictly less than $w(t)$ (as $t < 1 + 2t$), tends to $0$ as $t \to 0^+$, and tends to $\infty$ as $t \to \infty$ (since $t/(1+2t) \ge 1/3$ for $t \ge 1$). Continuity and the intermediate value theorem give a unique $t_1 > 0$ with $d(t_1) = \delta$.

(c) Direct algebraic simplification yields $c(t) - (1+t) = ((w+\delta t) - (1+t)(w-\delta))/(w-\delta) = ((1+2t)\delta - t w)/(w-\delta) = (1+2t)(\delta - d(t))/(w-\delta)$, and writing $c(t) = 1 + \delta(1+t)/(w(t)-\delta)$ gives $c'(t) = \delta((w(t)-\delta) - (1+t)w'(t))/(w(t)-\delta)^2 = \delta(\varphi(t)-\delta)/(w(t)-\delta)^2$.

(d) Using (a), $d(t) - \varphi(t) = w(t)\bigl(\frac{t}{1+2t} - \frac{A(t)}{pt(1+s)}\bigr) = \frac{w(t)(pt^2(1+s) - (1+2t)A(t))}{pt(1+s)(1+2t)}$, and expanding $pt^2(1+s) - (1+2t)(pt - 1 + s(t-p))$ gives $D(t)$ identically.

(e) Differentiating $\varphi(t) = w(t)A(t)/(pt(1+s))$ with $s' = (p-1)s/t$ and $w'/w = B/(pt(1+t)(1+s))$ yields $\varphi'(t) = w(t) K(t)/(p^2 t^2 (1+t)(1+s)^2)$ after collecting powers of $s$ and $t$. As $t \to 0^+$, $A(t) \to -1$ while $w(t)/(pt) \sim t^{(1-p)/p}/p \to \infty$, so $\varphi(t) \to -\infty$. As $t \to \infty$, $A(t)/(pt(1+s)) \to 1/p$ while $w(t) \to \infty$, so $\varphi(t) \to +\infty$. Continuity gives existence of a root of $\varphi(t) = \delta$; if $K > 0$ on $(0,1) \cup (1,\infty)$, then $\varphi$ is strictly increasing on $(0,1]$ and on $[1,\infty)$, hence on $(0,\infty)$, giving uniqueness.

(f) If $w(t) > \delta$ and $\delta < \varphi(t)$, continuity of $w$ and $\varphi$ at $t$ yields $u \in (0, t)$ such that $w > \delta$ and $\varphi > \delta$ on $[u, t]$. By (c), $c' > 0$ on $(u, t)$, so $c(u) < c(t)$.

(g) Let $t_0 > 0$ satisfy $w(t_0) = \delta$. Then $c(u) \to +\infty$ as $u \to t_0^+$ (as $w(u) - \delta \to 0^+$ while $w(u) + \delta u \ge \delta$) and as $u \to \infty$ (for $u \ge 1$, $h(u) = u(1 + u^{p-1})/(1 + u) \le 2 u^{p-1}$, so $w(u) \le 2^{1/p} u^{(p-1)/p}$ and hence $c(u) > \delta u / w(u) \ge \delta\, 2^{-1/p} u^{1/p} \to \infty$). Thus $c$ exceeds $c(t_0 + 1)$ outside a compact interval $[a, b] \subset (t_0, \infty)$ containing $t_0 + 1$, so its minimum on $[a, b]$ is a global minimum on $(t_0, \infty)$.
\end{proof}

\section{Sign analysis of \texorpdfstring{$K$}{K} and \texorpdfstring{$D$}{D}}

The transition structure across all regimes $p > 1$ reduces to four elementary sign facts for $K(t)$ and $D(t)$.

\begin{lemma}[Sign lemma for $K$ and $D$]\label{lem:signs}
Let $t > 0$.
\begin{enumerate}
\item[(a)] If $1 < p \le 3$ and $t \ne 1$, then $K(t) > 0$.
\item[(b)] If $1 < p < 2$, then $D(t)/t^2$ is strictly decreasing on $(0, \infty)$. Moreover, $D(t) > 0$ whenever $(2 - p)t \le 1/2$, and $D(4/(2-p)) < 0$. Consequently, $D$ has a unique positive root $t^*(p) > \frac{1}{2(2-p)}$, with $D(t) > 0$ for $0 < t < t^*(p)$ and $D(t) < 0$ for $t > t^*(p)$.
\item[(c)] If $2 \le p \le 3$, then $D(t) > 0$ for all $t > 0$.
\item[(d)] If $p > 4$, then $D(1/2) < 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $1 < p \le 2$, then $-(p - 2) = 2 - p \ge 0$, so all three terms of $K(t)$ are nonnegative and $2pt(1+s)^2 > 0$. Now suppose $2 \le p \le 3$ and $t \ne 1$. Dividing $K(t)$ by $t^p = s t > 0$ gives
\[
\frac{K(t)}{t^p} = (p - 1)(t^p + t^{-p} - 2) + 2p(t^{p-1} + t^{1-p} + 2) - p(p - 1)(p - 2)(t + t^{-1} + 2).
\]
For any $r \ge 1$ and $x \ge 0$, the function $f(x) := (\cosh(rx) - 1) - r^2(\cosh x - 1)$ satisfies $f(0) = f'(0) = 0$ and $f''(x) = r^2(\cosh(rx) - \cosh x) \ge 0$, so $\cosh(rx) - 1 \ge r^2(\cosh x - 1)$. Setting $x = |\ln t|$ yields $t^a + t^{-a} - 2 \ge a^2(t + t^{-1} - 2)$ for every $a \ge 1$. Applying this to $a = p$ and $a = p - 1$ with $\eta := t + t^{-1} - 2 = (t - 1)^2/t > 0$ gives
\begin{align*}
\frac{K(t)}{t^p}
&\ge \bigl((p - 1)p^2 + 2p(p - 1)^2 - p(p - 1)(p - 2)\bigr)\,\eta + 4p\bigl(2 - (p - 1)(p - 2)\bigr) \\
&= 2p^2(p - 1)\,\eta + 4p\bigl(2 - (p - 1)(p - 2)\bigr) > 0,
\end{align*}
since $(p - 1)(p - 2) \le 2$ for $p \in [2, 3]$ and $2p^2(p-1)\eta > 0$.

(b) Let $k := 2 - p \in (0, 1)$, so $p = 2 - k$ and $s = t^{1-k}$. Differentiating $G(t) := D(t)/t^2$ directly gives
\[
t^3 G'(t) = -k(1 - k)s(t + 1)^2 - k(s t + t) - 2(s + 1) < 0,
\]
so $G$ is strictly decreasing on $(0, \infty)$.

Next assume $k t \le 1/2$, and write $C(t) := p + (2p-1)t + (p-2)t^2 = 2 + 3t - k(1+t)^2$.
If $t \le 1$, then $s = t^{1-k} \ge t$ and $C(t) \ge 2 + 3t - (1+t)^2 = 1 + t - t^2 > 0$, whence
\[
D(t) \ge 1 + k t - (2 - k)t^2 + t\bigl(2 + 3t - k(1+t)^2\bigr) = (1 + t)^2 - k t^2(1 + t) \ge 1 + 2t - t^3 > 0.
\]
If $t > 1$, set $r := k t \le 1/2$ and $y := \sqrt{t} > 1$. Note that $C(t) = 2 + 3t - r(1+t)^2/t > 0$ (since $r \le 1/2$ and $2t(2+3t) - (1+t)^2 = 5t^2 + 2t - 1 > 0$). Using $e^{-u} \ge 1 - u$ and $\ln t = 2\ln y \le 2(y - 1)$, we have
\[
s = t e^{-k \ln t} \ge t(1 - k \ln t) \ge t - 2 r(y - 1).
\]
Since $C(t) > 0$, substituting this lower bound gives $D(t) \ge L(r, y) := \tilde{A}(y) + r \tilde{B}(y) + r^2 C_0(y)$, where
\[
\tilde{A}(y) = (y^2 + 1)^2, \qquad \tilde{B}(y) = -y^4 - 6y^3 + 5y^2 - 4y + 4, \qquad C_0(y) = \frac{2(y - 1)(y^2 + 1)^2}{y^2}.
\]
Setting $E(y) := L(1/2, y) = \tilde{A}(y) + \frac{1}{2}\tilde{B}(y) + \frac{1}{4}C_0(y)$, we have
\[
L(r, y) - E(y) = \Bigl(r - \frac{1}{2}\Bigr)\Bigl(\tilde{B}(y) + \Bigl(r + \frac{1}{2}\Bigr)C_0(y)\Bigr).
\]
Since $r \le 1/2$ and $C_0(y) > 0$, we have $\tilde{B}(y) + (r + 1/2)C_0(y) \le \tilde{B}(y) + C_0(y) = -Q(y)/y^2$, where with $u := y - 1 > 0$,
\[
Q(1 + u) = u^6 + 10 u^5 + 32 u^4 + 48 u^3 + 37 u^2 + 12 u + 2 > 0.
\]
Hence $L(r, y) \ge E(y)$. Moreover,
\[
2 y^2 E(y) = y^6 - 5y^5 + 8y^4 - 2y^3 + 4y^2 + y - 1
= u^6 + u^5 - 2 u^4 + 11 u^2 + 16 u + 6 > 0
\]
(for $u \ge 1$, $u^6 + u^5 - 2u^4 \ge 0$; for $0 < u < 1$, $-2u^4 + 11u^2 > 9u^2 > 0$). Thus $D(t) > 0$ whenever $kt \le 1/2$.

Finally, at $b := 4/k > 4$, we have $C(b) = -6 - k - 4/k < 0$ and $1 + k b - (2-k)b^2 = (5k^2 + 16k - 32)/k^2 < 0$, so $D(b) < 0$. By continuity and strict decrease of $G(t) = D(t)/t^2$, $D$ has a unique positive root $t^*(p) \in (\frac{1}{2k}, \frac{4}{k})$ with $D > 0$ on $(0, t^*(p))$ and $D < 0$ on $(t^*(p), \infty)$.

(c) Write $q := p - 2 \in [0, 1]$, so $s = t^{1+q}$ and $C(t) = (2+q) + (3+2q)t + q t^2 > 0$. If $t \le 1$, then $s = t^{1+q} \ge t^2$, giving
\[
D(t) \ge 1 - q t - (2+q)t^2 + t^2\bigl((2+q) + (3+2q)t + q t^2\bigr)
= (1 - q)(1 + 3t^3) + q\bigl((1 - t) + t^3(t + 5)\bigr) > 0.
\]
If $t \ge 1$, then $s \ge t$, giving
\[
D(t) \ge 1 - q t - (2+q)t^2 + t\bigl((2+q) + (3+2q)t + q t^2\bigr)
= 1 + 2t + (1 + q)t^2 + q t^3 > 0.
\]

(d) At $t = 1/2$, $s = 2^{1-p}$, so
\[
D(1/2) = 2 - \frac{3}{4}p + \Bigl(\frac{9}{4}p - 1\Bigr) 2^{1-p}.
\]
For $p > 4$, we have $\frac{9}{4}p - 1 > 0$ and $2^{1-p} < 2^{-3} = \frac{1}{8}$, whence
\[
D(1/2) < 2 - \frac{3}{4}p + \frac{9p - 4}{32} = \frac{15(4 - p)}{32} < 0. \qedhere
\]
\end{proof}

\section{Proof of the main theorems}

\begin{theorem}[Single-threshold transition for $1 < p < 2$ and uniqueness for $1 < p \le 3$]\label{thm:trans}
\leavevmode
\begin{enumerate}
\item[(a)] For every $1 < p \le 3$ and $\delta > 0$, both the intersection price $\rho_1 \in (0, 1)$ (solving $1/w_2(\rho_1) = v_2(\rho_1)/\rho_1$) and the minimizer $\rho_2 \in (0, 1)$ of $v_2/\rho$ are unique.
\item[(b)] For every $1 < p < 2$, let $t^*(p) > 0$ be the unique root of $D(p, t) = 0$ from Lemma~\ref{lem:signs}(b) and set $\tau(p) := d_p(t^*(p)) > 0$. Then:
\begin{itemize}
\item if $0 < \delta < \tau(p)$, then $\rho_1 < \rho_2$ and $\rho_1$ minimizes $F_{p,\delta}$ on $(0, 1)$;
\item if $\delta > \tau(p)$, then $\rho_2 < \rho_1$ and $\rho_2$ minimizes $F_{p,\delta}$ on $(0, 1)$.
\end{itemize}
\item[(c)] $\lim_{p \to 2^-} \tau(p) = \infty$: for every $M \in \R$, there exists $p_0 < 2$ such that for all $p \in (\max(1, p_0), 2)$ and all $0 < \delta \le M$, $\rho_1 < \rho_2$ and $\rho_1$ minimizes $F_{p,\delta}$ on $(0, 1)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Fix $1 < p \le 3$ and $\delta > 0$. By Lemma~\ref{lem:bridge} and Lemma~\ref{lem:calc}(b)--(c), intersection prices correspond bijectively via $\rho = \rho(t)$ to solutions of $d(t) = \delta$, which has a unique positive root $t_1$; hence $\rho_1 = \rho(t_1)$ is unique. By Lemma~\ref{lem:signs}(a) and Lemma~\ref{lem:calc}(e), $\varphi$ is strictly increasing on $(0, \infty)$ and $\varphi(t) = \delta$ has a unique positive root $t_2$ (which satisfies $w(t_2) > \varphi(t_2) = \delta$). By Lemma~\ref{lem:calc}(c), $c$ is strictly decreasing on $\{u \in (0, t_2] : w(u) > \delta\}$ and strictly increasing on $[t_2, \infty)$. Thus $t_2$ is the unique global minimizer of $c$ on $\{u > 0 : w(u) > \delta\}$, and by Lemma~\ref{lem:bridge}(c), $\rho_2 = \rho(t_2)$ is the unique minimizer of $v_2/\rho$ on $(0, 1)$.

(b) Fix $1 < p < 2$ and $\delta > 0$, with $t_1, t_2$ as in (a).
\begin{itemize}
\item Suppose $\delta < \tau(p) = d(t^*(p))$. Since $d$ is strictly increasing, $t_1 < t^*(p)$, so $D(t_1) > 0$ by Lemma~\ref{lem:signs}(b), hence $\varphi(t_1) < d(t_1) = \delta = \varphi(t_2)$ by Lemma~\ref{lem:calc}(d). Strict monotonicity of $\varphi$ gives $t_1 < t_2$, so $\rho_1 < \rho_2$. For any feasible $u$: if $u < t_1 < t_2$, then $c$ decreases strictly on $[u, t_1]$, so $\max(1+u, c(u)) \ge c(u) > c(t_1) = 1 + t_1$; if $u \ge t_1$, then $\max(1+u, c(u)) \ge 1+u \ge 1+t_1 = \max(1+t_1, c(t_1))$. Thus $t_1$ minimizes $u \mapsto \max(1+u, c(u))$, and $\rho_1$ minimizes $F_{p,\delta}$.
\item Suppose $\delta > \tau(p)$. Then $t_1 > t^*(p)$, so $D(t_1) < 0$, $\varphi(t_1) > \delta = \varphi(t_2)$, and therefore $t_2 < t_1$ ($\rho_2 < \rho_1$). Since $d(t_2) < d(t_1) = \delta$, Lemma~\ref{lem:calc}(c) gives $1 + t_2 < c(t_2)$, so $\max(1 + t_2, c(t_2)) = c(t_2)$. For every feasible $u$, $\max(1 + u, c(u)) \ge c(u) \ge c(t_2) = \max(1 + t_2, c(t_2))$. Hence $\rho_2$ minimizes $F_{p,\delta}$.
\end{itemize}

(c) For $3/2 \le p < 2$ and $t \ge 1$, we have $s = t^{p-1} \ge t^{1/2}$, $h(t) = \frac{t(1+s)}{1+t} \ge \frac{1}{2} t^{1/2}$, and (using $h(t) \ge 1$ for $t \ge 4$ so $h(t)^{1/p} \ge h(t)^{1/2}$) $w(t) \ge t^{1/4}/\sqrt{2}$, while $t/(1+2t) \ge 1/3$. Thus $d_p(t) \ge t^{1/4}/(3\sqrt{2})$ for all $t \ge 4$ and $3/2 \le p < 2$. Given $M \in \R$, choose $T := \max\bigl(4,\, (3\sqrt{2}\max(M, 0))^4\bigr) \ge 1$ so that $d_p(t) \ge M$ whenever $3/2 \le p < 2$ and $t \ge T$. Put $p_0 := \max(3/2,\, 2 - \frac{1}{2T}) < 2$. For any $p \in (p_0, 2)$, we have $(2-p)T < 1/2$, so $t^*(p) > \frac{1}{2(2-p)} > T$ by Lemma~\ref{lem:signs}(b). Choosing $t' := (T + t^*(p))/2 \in (T, t^*(p))$ yields $M \le d_p(t') < d_p(t^*(p)) = \tau(p)$. Therefore every $\delta \in (0, M]$ satisfies $\delta < \tau(p)$, and (b) applies.
\end{proof}

\begin{theorem}[Optimality of the intersection price for $2 \le p \le 3$]\label{thm:le3}
For every $2 \le p \le 3$ and every $\delta > 0$, the unique intersection price $\rho_1$ and the unique minimizer $\rho_2$ of $v_2/\rho$ satisfy $\rho_1 < \rho_2$, and $\rho_1$ minimizes $F_{p,\delta}$ on $(0, 1)$.
\end{theorem}

\begin{proof}
Let $t_1, t_2 > 0$ be the unique roots of $d(t_1) = \delta$ and $\varphi(t_2) = \delta$ from Theorem~\ref{thm:trans}(a). By Lemma~\ref{lem:signs}(c), $D(t_1) > 0$, so Lemma~\ref{lem:calc}(d) yields $\varphi(t_1) < d(t_1) = \delta = \varphi(t_2)$. Strict monotonicity of $\varphi$ (Lemma~\ref{lem:signs}(a) and Lemma~\ref{lem:calc}(e)) gives $t_1 < t_2$, hence $\rho_1 < \rho_2$, and the same two-case check as in Theorem~\ref{thm:trans}(b) shows that $t_1$ minimizes $u \mapsto \max(1 + u, c(u))$, so $\rho_1$ minimizes $F_{p,\delta}$ on $(0, 1)$.
\end{proof}

\begin{theorem}[Suboptimality of the intersection price for $p > 4$]\label{thm:disproof}
For every $p > 4$, set $\delta := d_p(1/2) = \frac{1}{4}\bigl(\frac{1 + 2^{1-p}}{3}\bigr)^{1/p} > 0$. Then the unique intersection price $\rho_1 = \rho(1/2) \in (0, 1)$ does not minimize $F_{p,\delta}$ on $(0, 1)$: there exists $\rho' \in (0, \rho_1)$ with $F_{p,\delta}(\rho') < F_{p,\delta}(\rho_1) = 3/2$.
\end{theorem}

\begin{proof}
Fix $p > 4$ and $\delta := d_p(1/2) > 0$. By Lemma~\ref{lem:calc}(b)--(c), $t_1 = 1/2$ is the unique positive root of $d_p(t) = \delta$, satisfies $w_p(1/2) > \delta$, and corresponds to the unique intersection price $\rho_1 = \rho(1/2) \in (0, 1)$ with $F_{p,\delta}(\rho_1) = 1 + 1/2 = 3/2$. By Lemma~\ref{lem:signs}(d), $D(1/2) < 0$, so Lemma~\ref{lem:calc}(d) gives $\delta = d_p(1/2) < \varphi_p(1/2)$. Applying Lemma~\ref{lem:calc}(f) at $t = 1/2$ yields $u \in (0, 1/2)$ with $w_p(u) > \delta$ and $c(u) < c(1/2) = 3/2$. Since also $1 + u < 3/2$, we have $\max(1 + u, c(u)) < 3/2 = \max(1 + 1/2, c(1/2))$. By Lemma~\ref{lem:bridge}, $\rho' := \rho(u) \in (0, \rho_1)$ satisfies $F_{p,\delta}(\rho') < F_{p,\delta}(\rho_1)$.
\end{proof}

\begin{corollary}[Disproof of Conjecture~4.1]\label{cor:disproof}
Part~(ii) of Conjecture~4.1 of~\cite{kleer2024expectation} is false (taking e.g.\ $p = 5$ and $\delta = d_5(1/2)$), and the formalized proposition \lean{RatioTransitionConjecture} of~\cite{fp2024} is false.
\end{corollary}

\section{Numerical picture across regimes}\label{sec:num}

To complement the formal theorems, we evaluated the problem independently by direct root-finding of~\eqref{eq:disp} and grid search in $\rho \in (0, 1)$ (maximum discrepancy between direct $\rho$-evaluation and the $t$-parametrization $3.6 \times 10^{-15}$). Table~\ref{tab:tau} records the exact transition threshold $\tau(p) = d_p(t^*(p))$ for $1 < p < 2$, illustrating the divergence $\tau(p) \to \infty$ as $p \to 2^-$ proved in Theorem~\ref{thm:trans}(c).

\begin{table}[htbp]
\centering
\caption{Transition root $t^*(p)$, threshold $\tau(p) = d_p(t^*(p))$, and intersection price $\rho_1(\tau(p))$ for $1 < p < 2$.}
\label{tab:tau}
{\small
\begin{tabular}{@{}ccccccccc@{}}
\toprule
$p$ & $1.1$ & $1.3$ & $1.5$ & $1.7$ & $1.9$ & $1.95$ & $1.98$ & $1.99$ \\
\midrule
$t^*(p)$ & $1.6830$ & $1.8676$ & $2.2003$ & $2.9959$ & $7.6007$ & $15.847$ & $43.563$ & $91.983$ \\
$\tau(p)$ & $0.4852$ & $0.5212$ & $0.5820$ & $0.7111$ & $1.2429$ & $1.8708$ & $3.2039$ & $4.7168$ \\
$\rho_1(\tau(p))$ & $0.6145$ & $0.6056$ & $0.5926$ & $0.5715$ & $0.5309$ & $0.5153$ & $0.5057$ & $0.5027$ \\
\bottomrule
\end{tabular}
}
\end{table}

For $p > 3$, the numerator $K(p, t)$ of $\varphi'(t)$ becomes negative near $t = 1$, so $\varphi(t)$ acquires a local maximum $\varphi_{\max}(p)$ on $(0, 1)$ and the equation $\varphi(t) = \delta$ has three roots $t_a < t_b < 1 < t_c$ whenever $0 < \delta < \varphi_{\max}(p)$. Correspondingly, $c(t)$ has two local minima ($t_a$ and $t_c$) separated by a local maximum ($t_b$). As long as $D(p, t) > 0$ for all $t > 0$, every root $r$ of $\varphi(r) = \delta$ still satisfies $d(r) > \varphi(r) = \delta = d(t_1)$, hence $r > t_1$, so $c$ remains strictly decreasing on $(t_0, t_1]$ and $\rho_1$ remains optimal. Since $D(p, t) > 0$ for all $t \ge 1$ whenever $p \ge 2$ (as $s = t^{p-1} \ge t$ gives $D(p, t) \ge 1 + 2t + (p - 1)t^2 + (p - 2)t^3 > 0$), any sign change of $D(p, \cdot)$ occurs on $(0, 1)$. Moreover, Lemma~\ref{lem:calc}(f) implies that the onset $p_c$ of suboptimality of $\rho_1$ equals $p_D := \inf\{p > 2 : \min_{t \in (0, 1)} D(p, t) < 0\}$ exactly: if $D(p, t) > 0$ everywhere then $\rho_1$ is optimal for all $\delta > 0$, whereas if $D(p, t_1) < 0$ for some $t_1 > 0$ then $\rho_1$ fails at $\delta = d_p(t_1)$. Solving $D = \partial_t D = 0$ numerically yields $p_c = p_D \approx 3.978294$ (attained at $t \approx 0.45592$).

For $p > p_D$, Table~\ref{tab:fail} compares the interval of dispersions where $D(p, t_1) < 0$ (our local derivative witness in Theorem~\ref{thm:disproof}) with the full global failure window $(\delta_{\mathrm{lo}}, \delta_{\mathrm{hi}})$ where $\min_{\rho \in (0,1)} F_{p,\delta}(\rho) < F_{p,\delta}(\rho_1)$. Notably, $\delta_{\mathrm{lo}}$ coincides with the left endpoint of $\{D < 0\}$, while $\delta_{\mathrm{hi}}$ extends strictly beyond the right endpoint of $\{D < 0\}$: even after $t_1$ passes the second root $t_{D2}$ of $D$ (so $c'(t_1) < 0$ again), the left local minimum $c(t_a)$ stays strictly below $1 + t_1$ until $c(t_a) = 1 + t_1$. At $\delta = d_p(1/2)$, the optimal price is attained at the left local minimum $\rho(t_a) < \rho_1$, whereas the global minimum of $v_2/\rho$ lies at the right local minimum $\rho_2 = \rho(t_c) > \rho_1$ (where $1/w_2 > v_2/\rho$). Thus the numerical ordering $\rho_1 < \rho_2$ appears to persist even for $p > 4$, while the optimality of $\rho_1$ breaks down across an explicit open window of $\delta$.

\begin{table}[htbp]
\centering
\caption{Failure of the intersection price for $p > 4$: comparison of the $D < 0$ window, the full global failure window $(\delta_{\mathrm{lo}}, \delta_{\mathrm{hi}})$, and the concrete witness $\delta = d_p(1/2)$ (where $F_{p,\delta}(\rho_1) = 1.5$ and $\rho_1 = 0.75$).}
\label{tab:fail}
{\footnotesize
\begin{tabular}{@{}cccccc@{}}
\toprule
$p$ & $D < 0$ window in $\delta$ & Full failure window $(\delta_{\mathrm{lo}}, \delta_{\mathrm{hi}})$ & $d_p(1/2)$ & $\rho(t_a)$ at $d_p(1/2)$ & $F(\rho(t_a))$ \\
\midrule
$4.5$ & $(0.13105,\, 0.24518)$ & $(0.13105,\, 0.26722)$ & $0.19957$ & $0.72990$ & $1.49389$ \\
$5$   & $(0.11818,\, 0.26451)$ & $(0.11818,\, 0.30662)$ & $0.20313$ & $0.72580$ & $1.48539$ \\
$6$   & $(0.10329,\, 0.28471)$ & $(0.10329,\, 0.35450)$ & $0.20924$ & $0.72354$ & $1.47047$ \\
$8$   & $(0.08436,\, 0.30239)$ & $(0.08436,\, 0.40511)$ & $0.21813$ & $0.72289$ & $1.44962$ \\
$10$  & $(0.07150,\, 0.31059)$ & $(0.07150,\, 0.43392)$ & $0.22403$ & $0.72339$ & $1.43525$ \\
\bottomrule
\end{tabular}
}
\end{table}

\begin{remark}[Remaining gap $3 < p \le 4$]
Our formal proofs cover $1 < p \le 3$ (Theorems~\ref{thm:trans} and~\ref{thm:le3}) and $p > 4$ (Theorem~\ref{thm:disproof}). Numerically, intersection optimality holds on $(3, p_D]$ and fails for $p > p_D \approx 3.978294$ (for example, at $p = 4$ the maximum violation margin is $\approx 1.78 \times 10^{-5}$). Certifying the exact transition exponent $p_D$ and resolving whether $c(t_c) < c(t_a)$ (i.e.\ $\rho_1 < \rho_2$) holds for all $p > p_D$ remain open analytical questions.
\end{remark}

\section{Lean formalization}\label{sec:lean}

The proofs of Lemmas~\ref{lem:bridge}--\ref{lem:signs}, Theorems~\ref{thm:trans}--\ref{thm:disproof}, and Corollary~\ref{cor:disproof} are formalized in Lean~4 with Mathlib~\cite{mathlib2020} (v4.36.0) across seven self-contained modules in the namespace \lean{PowRatio} (3,282 lines total), available at \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit {\small\texttt{abe1a6cdb8dc007fd6658b2e988851ca5da172f8}}:
\begin{itemize}
\item {\small\nolinkurl{Proofs/PowRatioDefs.lean}} (125 lines): verbatim copies of the seven upstream definitions from~\cite{fp2024}, including the conjecture statement \lean{RatioTransitionConjecture}, together with the $t$-parametrization functions (\lean{ww}, \lean{price}, \lean{cc}, \lean{phi}, \lean{dd}, \lean{dN}, \lean{kN});
\item {\small\nolinkurl{Proofs/PowRatioBridge.lean}} (448 lines): Lemma~\ref{lem:bridge} (13 exported bridge theorems);
\item {\small\nolinkurl{Proofs/PowRatioCalc.lean}} (1,268 lines): Lemma~\ref{lem:calc} (15 exported calculus theorems);
\item {\small\nolinkurl{Proofs/PowRatioSign.lean}}, {\small\nolinkurl{PowRatioSign2.lean}}, {\small\nolinkurl{PowRatioSign3.lean}} (1,007 lines total): Lemma~\ref{lem:signs} and the growth lower bound \lean{dd\_large};
\item {\small\nolinkurl{Proofs/PowRatioMain.lean}} (434 lines): Theorems~\ref{thm:trans}--\ref{thm:disproof} and Corollary~\ref{cor:disproof}.
\end{itemize}
Table~\ref{tab:lean} lists the six top-level declarations verified in {\small\nolinkurl{Proofs/Check/PowRatioMain.lean}}. All six depend only on \lean{propext}, \lean{Classical.choice}, and \lean{Quot.sound}, with no \lean{sorry} and no \lean{native\_decide}. In Lean, {\small\lean{exists\_threshold}} and {\small\lean{exists\_not\_isMinOn\_intersection}} are stated existentially (witnessed internally by $\tau = d_p(t^*(p))$ and $\delta = d_p(1/2)$, $\rho' < \rho_1$), while {\small\lean{threshold\_tendsto\_atTop}} gives the equivalent operational form of Theorem~\ref{thm:trans}(c). Lemma~\ref{lem:calc}(g) ({\small\lean{exists\_isMinOn\_cc}}) is proved in {\small\nolinkurl{Proofs/PowRatioCalc.lean}} and is not invoked by the six checked declarations in {\small\nolinkurl{Proofs/Check/PowRatioMain.lean}}. The numerical values in Tables~\ref{tab:tau}--\ref{tab:fail} and the estimate $p_c = p_D \approx 3.978294$ are not formalized in Lean.

\begin{table}[htbp]
\centering
\caption{Main declarations in the namespace \lean{PowRatio} checked in {\small\nolinkurl{Proofs/Check/PowRatioMain.lean}}.}
\label{tab:lean}
{\footnotesize
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration \\
\midrule
Theorem~\ref{thm:trans}(a) (uniqueness of $\rho_1, \rho_2$ for $1 < p \le 3$) & \lean{existsUnique\_intersection\_and\_minimizer} \\
Theorem~\ref{thm:trans}(b) (transition threshold $\tau(p)$ for $1 < p < 2$) & \lean{exists\_threshold} \\
Theorem~\ref{thm:trans}(c) ($\tau(p) \to \infty$ as $p \to 2^-$) & \lean{threshold\_tendsto\_atTop} \\
Theorem~\ref{thm:le3} (intersection optimality for $2 \le p \le 3$) & \lean{intersectionOptimal\_of\_le\_three} \\
Theorem~\ref{thm:disproof} (suboptimality of $\rho_1$ for $p > 4$) & \lean{exists\_not\_isMinOn\_intersection} \\
Corollary~\ref{cor:disproof} (disproof of Conjecture~4.1) & \lean{not\_ratioTransitionConjecture} \\
\bottomrule
\end{tabular}
}
\end{table}

\section*{Acknowledgments}
This note and its Lean~4 formalization were generated primarily with AI systems (Claude, Gemini, and other AI models) under the supervision of Yufeng Liu, who assumes responsibility for verification and release; no human author is claimed.

\end{document}